\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern}\usepackage{microtype}
\usepackage{amssymb,mathtools}\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\HH}{\mathbb H}
\newcommand{\diag}{\operatorname{diag}}\newcommand{\Img}{\operatorname{Im}}
\title[Linear extensions and real roots]{Which partial orders keep the average\\ of matching matrices real-rooted}
\author{Zackary Loevseth}\address{Independent researcher}\date{26 December 2026}
\begin{document}
\begin{abstract}
For a graph $G$ with a labelling $\lambda$ let $B_\lambda$ be the skew-adjacency matrix of the orientation given by $\lambda$. Schubr conjectured that the average of $\det(xI+iB_\lambda)$ over the linear extensions of a partial order on the vertices has only real roots. We show that this is false and determine when it holds. Call an element of a partial order \emph{free} if it is comparable to no other element. If at most three elements are not free, the average is real-rooted for every graph, also with real edge weights and diagonal shifts. If four or more elements are not free, there is a graph containing them, with all further vertices free, whose average has a nonreal root. The positive part follows from a stronger statement: every probability law on the relative order of three marked vertices gives a real stable polynomial. The smallest counterexamples have seven vertices. The positive part and the failure of the conjecture are also proved in Lean.
\end{abstract}
\maketitle

\section{Results}
Let $G$ be a finite simple graph on $V$, $|V|=n$. A labelling is a bijection $\lambda:V\to\{1,\dots,n\}$, and $B_\lambda$ is the skew-symmetric matrix with $(B_\lambda)_{uv}=1$ if $uv$ is an edge and $\lambda(u)<\lambda(v)$, $-1$ if $uv$ is an edge and $\lambda(u)>\lambda(v)$, and $0$ otherwise. For a partial order $P$ on $V$ write $\mathcal L(P)$ for the set of labellings with $\lambda(u)<\lambda(v)$ whenever $u<_Pv$, and
\[ A_{G,P}(x)=\frac1{|\mathcal L(P)|}\sum_{\lambda\in\mathcal L(P)}\det(xI+iB_\lambda). \]
Mira-Albanés \cite{MA} conjectured that $A_{G,P}$ is real-rooted when $P$ is an antichain. This is now a theorem with several proofs \cite{TR,Cal,Tor,Sch}. Schubr \cite[Conjecture 7.1]{Sch} conjectured it for every $G$ and $P$. There $P$ and $G$ share the vertex set and nothing else is assumed.

\begin{theorem}\label{main}
\textup{(a)} If at most three elements of $P$ are not free, then $A_{G,P}$ has only real roots for every graph $G$ on $V$.
\textup{(b)} Let $Q$ be a partial order with at least four elements, none of them free. There is a finite simple graph $G$ whose vertex set contains $Q$ such that $A_{G,P}$ has a nonreal root, where $P$ is the partial order on $V(G)$ whose only relations are those of $Q$.
\end{theorem}

Part (a) is a special case of the next theorem. A polynomial in several variables is \emph{stable} if it has no zero with all variables in the open upper half-plane $\HH$, and \emph{real stable} if its coefficients are also real.

\begin{theorem}\label{three}
Let $a,b,c\in V$ be distinct and let $\pi$ be any probability law on the six orders of $a,b,c$. Choose the relative order of $a,b,c$ by $\pi$ and, given it, a uniform labelling of $V$ that induces it. For real $w_{uv}=w_{vu}$ let $W_{uv}=\pm w_{uv}$, with $+$ if $u$ comes before $v$ and $-$ otherwise, and $W_{uu}=0$. Then
\[ F(z)=\E\det\bigl(\diag(z_v)_{v\in V}+iW\bigr) \]
is real stable. In particular $F(x-d_v)_{v\in V}$ has only real zeros in $x$ for all real $d_v$.
\end{theorem}

\begin{proposition}\label{small}
\textup{(a)} Let $G$ be the disjoint union of the $4$-cycles $0123$ and $4567$ and let $P$ be the chain $0<4<1<5$. Then
$A_{G,P}(x)=(x^4-4x^2+\tfrac65)^2+\tfrac4{525}$, which has no real root.

\textup{(b)} There is a connected graph on seven vertices with a partial order $P$, all of whose relations are edges, for which $A_{G,P}(x)=\frac{x}{19}(19x^6-304x^4+260x^2-64)$. It has four nonreal roots.

\textup{(c)} For $n\le6$ every $A_{G,P}$ has only real roots.
\end{proposition}
Part (b) shows that the conjecture also fails for averages over the acyclic orientations, weighted by their numbers of labellings, that extend a given partial orientation. Part (c) is an exhaustive computation (Section~\ref{comp}).

\section{The two small examples}
In (a), a labelling of a $4$-cycle gives $\det(xI+iB)=x^4-4x^2+J$ with $J=2-2\prod B_{uv}\in\{0,4\}$, the product running once around the cycle. Put independent uniform points on $[0,1)$ and condition on $x_0<x_4<x_1<x_5$. The gaps $u,v,w$ between these four are three coordinates of a uniform point of the $4$-simplex, so $\E u^\alpha v^\beta w^\gamma=24\,\alpha!\beta!\gamma!/(4+\alpha+\beta+\gamma)!$. Rotate $x_0$ to $0$, so that $x_1=d$ is the distance of the two marks on the first cycle. The other two positions $x_2,x_3$ are still independent and uniform, and the product is $-1$ exactly when $d<x_2<x_3$ or $x_3<x_2<d$. So the mean of $J$ given the marks is $k(d)=2((1-d)^2+d^2)$. The same holds for the second cycle. Hence $\E J_1=\E J_2=\frac65$ and $\E J_1J_2=\E k(u+v)k(v+w)=\frac{152}{105}$. The cycles are disjoint, so with $h=x^4-4x^2$ the average is $h^2+\frac{12}5h+\frac{152}{105}$, which is the stated polynomial. The number $\frac4{525}$ is the covariance of $J_1$ and $J_2$.

For (b) take the vertices $0,\dots,6$, the edges
\[03,13,23,04,14,24,34,05,15,25,45,06,16,26,36,56\]
and the relations generated by $1<3,\ 1<5,\ 2<3,\ 2<5,\ 0<5,\ 3<4,\ 3<6,\ 5<6$. There are $38$ linear extensions, and summing the $38$ determinants gives the polynomial. With $y=x^2$ the cubic $19y^3-304y^2+260y-64$ has negative discriminant.

\section{Three marks: proof of Theorem \ref{three}}
\subsection*{Set-up}
Give the vertices positions in $[0,1)$: the marks get three uniform points in the order drawn from $\pi$, the others independent uniform points. Adding a constant modulo $1$ to all positions moves an initial segment of the order to its end. This changes the sign of the entries of $W$ across one cut, which is conjugation by a diagonal sign matrix, so the determinant and all its principal minors stay the same. Reversing the order transposes the matrix, so it also changes no principal minor. We call these two facts \emph{rotation} and \emph{reflection}.

\emph{Independent positions.} If all positions are independent, with any laws (points allowed), then $F$ is stable. This is known \cite{Tor,Sch}. A short proof: induct on the number of random positions. With none, $\diag(z)+iW$ has positive definite imaginary part. In general freeze the position of one vertex $j$. The conditional average is $z_jS+R_\omega$, where $S$ belongs to the matrix without $j$ and does not depend on the frozen value $\omega$. By induction $S\ne0$ and $\Img(-R_\omega/S)\le0$ when the other variables are in $\HH$. Averaging over $\omega$ keeps this.

For a multiaffine $f$ write $\Delta_{ij}f=\partial_if\,\partial_jf-f\,\partial_i\partial_jf$. A real multiaffine $f\neq0$ is stable if and only if $\Delta_{ij}f\ge0$ on $\R^V$ for all $i\neq j$ \cite[Theorem 5.6]{Br}.

\subsection*{The marked pairs}
Let $F_s$ be the average given the positions $s$ of the marks. It is stable. Fix real values of the unmarked variables and put $L=\partial_a\partial_b\partial_cF_s$, which does not depend on $s$. It is not the zero polynomial in the unmarked variables, so assume first $L\ne0$. The coefficients of $z_az_b$, $z_az_c$, $z_bz_c$ in $F_s$ involve one mark each and do not depend on $s$, by rotation. So after translations $t_a=z_a+\ell_a$, and so on, that are the same for all $s$,
\begin{equation}\label{cubic} F_s/L=t_at_bt_c-p_{ab}t_c-p_{ac}t_b-p_{bc}t_a+2r. \end{equation}
By rotation and reflection $p_{ab}$ depends only on $d=|s_a-s_b|$ and is symmetric under $d\mapsto1-d$. The same holds for the other two. A direct calculation gives
\begin{equation}\label{quad} \Delta_{ab}F_s/L^2=p_{ab}t_c^2-2r\,t_c+p_{ac}p_{bc}. \end{equation}
It is nonnegative for all real $t_c$, and so are its two analogues. Hence $p_{ab},p_{ac},p_{bc}\ge0$ and $r^2\le p_{ab}p_{ac}p_{bc}$.

\begin{lemma}\label{ineq}
Let $p_1,p_2,p_3$ be bounded nonnegative functions on $(0,1)$ with $p_i(d)=p_i(1-d)$, evaluated at the distances of the pairs $bc$, $ac$, $ab$. Then $\E\sqrt{p_1p_2p_3}\le\sqrt{\E p_1\,\E p_2\,\E p_3}$ for every $\pi$.
\end{lemma}
\begin{proof}
\emph{Step 1: the order is $a<b<c$ or its reverse.} By reflection we may take $a<b<c$. Rotate $b$ to $0$ and let $u,v$ be the new positions of $c$ and $a$. Then $u<v$, and $(u,v)$ has density $6(v-u)$, since $v-u$ is the length of the interval left for $b$. By the symmetry of the $p_i$ we may replace the density by $\rho(u,v)=3|u-v|$ on $(0,1)^2$: the map $(u,v)\mapsto(1-u,1-v)$ exchanges the two triangles. Put $f=\sqrt{p_1}$, $g=\sqrt{p_3}$, $h=\sqrt{p_2}$, let $m$ be the common marginal of $u$ and $v$, and let $\|\cdot\|$ be the $L^2$ norm for the law of the respective argument. We need $\int f(u)g(v)h(|u-v|)\rho\le\|f\|\,\|g\|\,\|h\|$.

Let first $f=g$. By Cauchy--Schwarz it is enough that $\int k(u)k(v)\rho\le(\int k\,dm)^2$ for $k=f^2$. Let $\beta(k,l)=\int k(u)l(v)\rho$. Then $\beta(1,1)=1$ and $\beta(k,1)=\int k\,dm$. If $\int_0^1k\,du=0$, then
\[ \beta(k,k)=-6\int_0^1\Bigl(\int_0^tk(u)\,du\Bigr)^2dt\le0. \]
So $\beta$ is positive definite on no two-dimensional space. If $\beta(k,k)>\beta(k,1)^2$ it would be so on the span of $1$ and $k$.

For general $f,g$ we may assume $\|f\|=\|g\|=1$ (the case of norm $0$ is trivial). As $h$ and $\rho$ are symmetric we may replace $f(u)g(v)$ by $\frac12(f(u)g(v)+g(u)f(v))\le q(u)q(v)$ with $q^2=\frac12(f^2+g^2)$. Now $\|q\|=1$ and the first case applies to $q$.

\emph{Step 2: any $\pi$.} Let $\alpha_1,\alpha_2,\alpha_3$ be the probabilities that the mark in the middle is $a$, $b$, $c$. Given that it is $a$, the pair $bc$ is the outer one. The law of the distance of an outer pair, made symmetric under $d\mapsto1-d$, is the same for all three, and so is that of a pair that is not outer. Let $P_i$ and $Q_i$ be the means of $p_i$ under these two laws. Both laws have positive densities on $(0,1)$, so if some $Q_i=0$ then $p_i=0$ almost everywhere and the claim holds. Scale to $Q_i=1$ and let $A_i=\sqrt{P_i}$. By Step 1, given the middle mark, the mean of $\sqrt{p_1p_2p_3}$ is at most $A_i$, with $i$ the index of the outer pair. So it is enough that for $\alpha_1+\alpha_2+\alpha_3=1$
\begin{equation}\label{alg} \Bigl(\sum_i\alpha_iA_i\Bigr)^2\le\prod_i(1-\alpha_i+\alpha_iA_i^2). \end{equation}
For $\alpha,\beta\ge0$ with $0<s=\alpha+\beta\le1$ one checks
\[ (1-\alpha+\alpha A^2)(1-\beta+\beta B^2)-\Bigl(1-s+\tfrac{(\alpha A+\beta B)^2}s\Bigr)=\alpha\beta\Bigl((1-AB)^2+\tfrac{1-s}s(A-B)^2\Bigr)\ge0. \]
Use this for $\alpha_1,\alpha_2$, write $\alpha_1A_1+\alpha_2A_2=sD$, and use it again for $s$ and $\alpha_3=1-s$ with $D$ and $A_3$.
\end{proof}
For the order $a<b<c$ alone the lemma is a case of a Brascamp--Lieb inequality for Dirichlet laws \cite[Proposition 14 in the arXiv version]{BCLM}.

Take the mean of \eqref{cubic}. It has the same form with $\bar p_{ab},\bar p_{ac},\bar p_{bc},\bar r$, and $\bar r^2\le\bar p_{ab}\bar p_{ac}\bar p_{bc}$ by Lemma \ref{ineq}. So \eqref{quad} for the means is nonnegative, and $\Delta_{ij}F\ge0$ for $i,j\in\{a,b,c\}$ whenever $L\ne0$, hence everywhere by continuity.

\subsection*{All pairs}
Induct on the number of unmarked vertices. For each $k\in V$ the polynomial $\partial_kF$ is stable: if $k$ is unmarked this is the induction hypothesis, and if $k$ is a mark, rotate one of the other two marks to $0$. The last mark then has some law, independent of the unmarked positions, and the case of independent positions applies.

Assume first that all $w_{uv}\ne0$. For distinct $i,j,k$ the polynomial $\Delta_{ij}F$ has degree at most $2$ in $z_k$, with leading coefficient $\Delta_{ij}\partial_kF\ge0$. This is not the zero polynomial, since the coefficient of $\prod_{l\ne i,j,k}z_l^2$ in it is $w_{ij}^2$. The discriminant of $\Delta_{ij}F$ in $z_k$ is symmetric in $i,j,k$ (it is Cayley's hyperdeterminant of the eight coefficients of $F$ in $z_i,z_j,z_k$; compare \cite{WW}). So if $\Delta_{ij}F\ge0$ everywhere, then the discriminant is $\le0$, and therefore $\Delta_{ik}F\ge0$ and $\Delta_{jk}F\ge0$ where the leading coefficients are positive, hence everywhere. Starting from the pair $ab$ we get all pairs containing $a$, and from these all pairs. So $F$ is stable. For general weights the inequalities $\Delta_{ij}F\ge0$ follow by continuity, and $F\ne0$ because it contains $\prod z_v$. This proves Theorem \ref{three} and Theorem \ref{main}(a).\qed

\section{Four or more elements: proof of Theorem \ref{main}(b)}
Let $Q$ have $N\ge4$ elements, none free. Give $Q$ the uniform law on $\{x\in[0,1)^N: x_u<x_v\text{ if }u<_Qv\}$ and all further vertices independent uniform positions. This is the uniform law on linear extensions. For $S\subset Q$ the \emph{shape} of $S$ is $(x_v)_{v\in S}$ up to rotation modulo $1$ and reflection. The shape of a pair at distance $d$ is $\min(d,1-d)$.

\begin{lemma}\label{reduce}
Suppose $Q=S\sqcup T$ with $|S|,|T|\ge2$ and the shapes of $S$ and $T$ are not independent. Then there are disjoint even cycles $C_1\supset S$ and $C_2\supset T$ of length at least $4$, whose other vertices are free, such that the products $\sigma_1,\sigma_2$ of the signs $B_{uv}$ around $C_1$ and $C_2$ have nonzero covariance.
\end{lemma}
\begin{proof}
Let $T=\{t_1,\dots,t_m\}$ and let the cycle run from $t_j$ to $t_{j+1}$ (indices modulo $m$) in $\ell_j\ge2$ steps through $\ell_j-1$ free vertices, with $\sum\ell_j$ even. Given the positions of $T$, the mean of the product of signs is $\prod_j\kappa_{\ell_j}(x_{t_{j+1}}-x_{t_j})$, where $\kappa_1$ is the function with $\kappa_1=1$ on $(0,1)$ and $\kappa_1(y-1)=-\kappa_1(y)$, and $\kappa_\ell$ is its $\ell$-fold convolution over $[0,1)$. The Fourier coefficient of $\kappa_\ell$ at $e^{i\pi(2k+1)y}$ is $(2/i\pi(2k+1))^\ell$.

We claim that a bounded real function $h$ on $(\R/\Z)^m$ that is invariant under rotation and reflection and orthogonal to all these products is $0$ almost everywhere. For $k\in\Z^m$ let $\hat h(k)=\int h\prod_je^{i\pi(2k_j+1)(x_{t_{j+1}}-x_{t_j})}$. The exponential product is a character of $(\R/\Z)^m$ of total frequency $0$, and every such character arises. Orthogonality says
\[ \sum_{k\in\Z^m}\hat h(k)\prod_j(2k_j+1)^{-\ell_j}=0\qquad(\ell_j\ge2,\ \textstyle\sum\ell_j\text{ even}). \]
So all moments of even total degree vanish for the finite signed measure on $[-1,1]^m$ that has mass $\hat h(k)\prod_j(2k_j+1)^{-2}$ at the point $\xi_k=(1/(2k_j+1))_j$. Even polynomials are dense in the even continuous functions, so the masses at $\xi_k$ and $-\xi_k$ add to $0$. Now $-\xi_k=\xi_{k'}$ with $k'_j=-k_j-1$, whose character is the inverse of that of $k$. By reflection invariance $\hat h(k')=\hat h(k)$, so $\hat h(k)=0$ for all $k$. This proves the claim.

If all covariances were $0$, apply the claim first for $S$ and then for $T$ to the difference between the joint density of $(x_S,x_T)$, averaged over separate rotations and reflections of $S$ and of $T$, and the product of its marginals. It would vanish, so the shapes would be independent.
\end{proof}

\begin{lemma}\label{dep}
$Q=S\sqcup T$ with $|S|=2$, $|T|\ge2$ and dependent shapes for some $S$.
\end{lemma}
\begin{proof}
\emph{Case 1: $Q$ has a least element $a$ and a greatest element $b$.} Let $S=\{a,b\}$ and $D=x_b-x_a$, which has density proportional to $d^{N-2}(1-d)$. Let $m=N-2$. Given $D=d$, the set $T$ is $x_a$ plus $d$ times $m$ independent uniform points, up to the names of the points. So for $\varepsilon<\min(d,1-d)$ the probability that $T$ lies in an arc of length $\varepsilon$ is $m(\varepsilon/d)^{m-1}-(m-1)(\varepsilon/d)^m$. Given that $\min(D,1-D)=\delta$, it is therefore
\[ \frac{2m\,\delta(1-\delta)\,\varepsilon^{m-1}-(m-1)\,\varepsilon^m}{\delta^m(1-\delta)+(1-\delta)^m\delta}. \]
For $m\ge3$ the coefficient of $\varepsilon^{m-1}$ is $2m/(\delta^{m-1}+(1-\delta)^{m-1})$, and for $m=2$ the whole is $4\varepsilon-\varepsilon^2/(\delta(1-\delta))$. Neither is constant in $\delta$.

\emph{Case 2: $Q$ has two minimal elements $a,b$ such that $T=Q\setminus\{a,b\}$ is not an antichain.} Let $S=\{a,b\}$ and suppose the shapes are independent. Let $U_a,U_b\subset T$ be the sets of elements above $a$ and $b$. They are not empty. Let $m=|T|=N-2$ and let $\sigma=(\sigma_1,\dots,\sigma_m)$ be a linear extension of $Q$ restricted to $T$. Consider the shape of $T$ in which $\sigma_1,\dots,\sigma_m$ follow each other around the circle with small gaps $g_1,\dots,g_{m-1}>0$. Let $I(g)$ be its density and $I_0(g)$ the density of this shape together with $x_a=x_b$, that is, $\lim_{\varepsilon\to0}(2\varepsilon)^{-1}$ of the density together with $|x_a-x_b|<\varepsilon$ (the event $|x_a-x_b|>1-\varepsilon$ contributes $0$ to the limit). Independence gives $I_0(g)=\kappa I(g)$ with a constant $\kappa$.

A set $T\subset[0,1)$ with this shape is given by an orientation and by the point where the circle is cut. If $T$ is placed consistently with $Q$, let $y_a$ and $y_b$ be the lowest positions in $U_a$ and $U_b$. It contributes $y_ay_b$ to $I$ and $\min(y_a,y_b)$ to $I_0$. Let $p\le r$ be the smallest indices of elements of $U_a$ and $U_b$ in $\sigma$, in increasing order. Let $\Gamma=\sum g_l$ and $G_j=g_1+\dots+g_{j-1}$. We expand to first order in $g$.
\begin{itemize}
\item Same orientation, cut in the large gap: $\sigma_1$ is at $t\in(0,1-\Gamma)$. The contributions are $\frac12-\Gamma+G_p$ to $I_0$ and $\frac13-\Gamma+\frac12(G_p+G_r)$ to $I$.
\item Same orientation, cut in the gap $g_l$: the order is $\sigma_{l+1},\dots,\sigma_m,\sigma_1,\dots,\sigma_l$, with the first block near $0$ and the second near $1$. The contribution to both is $g_l$ if this order is allowed by $Q$ and $U_a\cup U_b\subset\{\sigma_1,\dots,\sigma_l\}$, a condition we call $\mathcal A_l$. Otherwise it is of second order.
\item Opposite orientation, cut in the gap $g_l$: the order is $\sigma_l,\dots,\sigma_1,\sigma_m,\dots,\sigma_{l+1}$. The contribution to both is $g_l$ if this order is allowed and $U_a\cup U_b\subset\{\sigma_{l+1},\dots,\sigma_m\}$, a condition we call $\mathcal B_l$. Otherwise it is of second order.
\item Opposite orientation, cut in the large gap: not allowed, since $T$ is not an antichain.
\end{itemize}
At $g=0$ we get $\kappa=\frac32$. So for each $l$ the coefficient of $g_l$ in $I_0-\frac32I$ vanishes:
\begin{equation}\label{coef} \tfrac12+\tfrac14[l<p]-\tfrac34[l<r]-\tfrac12[\mathcal A_l]-\tfrac12[\mathcal B_l]=0\qquad(1\le l\le m-1). \end{equation}
If $p\le l<r$, then $\mathcal A_l$ and $\mathcal B_l$ fail and the left side is $-\frac14$. So $p=r$. If $p=r<m$, take $l=m-1$. Then $\mathcal B_l$ fails, so $\mathcal A_l$ holds. This says that $\sigma_m$ is comparable to no other element of $T$ and is not in $U_a\cup U_b$, so it is free in $Q$, a contradiction. So $p=r=m$ and $U_a=U_b=\{\sigma_m\}$. This holds for every $\sigma$, so $U_a=U_b=\{c\}$ where $c$ is the greatest element of $T$. Now take $l=m-1$ again. Here $\mathcal A_l$ fails and \eqref{coef} says that $\mathcal B_l$ fails, so the order $\sigma_{m-1},\dots,\sigma_1,\sigma_m$ is not allowed and $T\setminus\{c\}$ is not an antichain.

So $x<y$ for some $x,y\in T\setminus\{c\}$. Let $a'\le x$ be minimal in $Q$. Then $a'\ne a,b$, because $y$ is not in $U_a\cup U_b$. Apply all of the above to the minimal elements $a,a'$. The complement contains $b<c$, so it is not an antichain. As $a'<y$ and $a'<c$, the set of elements above $a'$ has more than one element. So for this pair the shapes are dependent.

\emph{Case 3: the rest.} Reversing $Q$ changes nothing, so by Case 1 we may assume that $Q$ has two minimal elements $a,b$, and by Case 2 that $T=Q\setminus\{a,b\}$ is an antichain. Its elements are not free, so each is above $a$ or $b$, and all are maximal. If $N\ge5$, take two of them. Their complement contains $a$, $b$ and a third element of $T$, so it is not an antichain, and Case 2 applies to the reverse of $Q$.

Let $N=4$ and $T=\{c,d\}$. Take $S=\{a,b\}$ and use the notation of Case 2 with the single gap $g$. Now both orientations are allowed. As $U_a\cup U_b=T$, one of $y_a,y_b$ is the lower of the two points. So the cuts in the small gap contribute in second order, and each orientation with the cut in the large gap contributes $\frac12-g$ to $I_0$ and $\frac13-g+\frac12g\,[r=2]$ to $I$, with its own $r$. Hence $\kappa=\frac32$, and the coefficient of $g$ in $I_0-\frac32I$ is $1-\frac34k$ with $k\in\{0,1,2\}$. It is not $0$.
\end{proof}

\begin{lemma}\label{tree}
Let $C_1,C_2$ be disjoint even cycles of lengths $L,M\ge4$ and suppose that $\sigma_1,\sigma_2$ have nonzero covariance. Then one can attach trees with free vertices to $C_1$ and $C_2$ such that the average for the resulting graph has a nonreal root.
\end{lemma}
\begin{proof}
For an even cycle of length $L$ one has $\det(xI+iB)=2T_L(x/2)-2(-1)^{L/2}\sigma$, with $T_L$ the Chebyshev polynomial and $\sigma=\pm1$ the product of signs. So the average for $C_1\sqcup C_2$ is $A(x)B(x)+C$, where $A$ and $B$ are the averages for the two cycles and $C\ne0$.

\emph{The polynomial $A(y_1)B(y_2)+C$ has a zero with $y_1,y_2\in\HH$.} Choose $y_2\in\HH$ such that $B(y_2)$ is not real. The equation $A(y_1)=-C/B(y_2)$ has no real solution, and its solutions come in pairs $\pm y_1$ because $L$ is even. So one of them lies in $\HH$.

Fix such a zero. Choose $\tau>0$ and real $u_j$, $s_j>2$ with $y_j=u_j+s_ji\tau$.

\emph{Attaching stars.} Join each vertex of a cycle to the centres of $n_\mu$ stars with $\mu$ leaves, for each $\mu\ge0$. These edges are bridges, so their signs do not matter. By taking Schur complements, the average is multiplied by a polynomial with only real zeros and $x$ is replaced on this cycle by
\[ \psi(x)=x-\sum_\mu n_\mu\frac x{x^2-\mu}. \]
Let $K$ be a large integer and $J=\lfloor K^{3/2}\rfloor$. Take $n_0=K^2$, and let the only other stars be $n_-$ with $K^2+J$ and $n_+$ with $K^2-J$ leaves. Then $\psi(K)=(n_--n_+)K/J$ and $\psi'(K)=2+(n_-+n_+)\frac{2K^2}{J^2}+\frac{n_--n_+}J$. For given $u\in\R$ and $s>2$ choose integers $n_\pm\ge0$ with $|n_--n_+-uJ/K|\le2$ and $|n_-+n_+-(s-2)K/2|\le2$. This is possible for large $K$ because $J/K=o(K)$. For bounded $t$ the second derivative of $\psi$ at $K+t$ is $O(K\cdot K^3/J^3)+O(1/K)=O(K^{-1/2})$. So $\psi(K+t)\to u+st$ as $K\to\infty$, uniformly for bounded complex $t$.

Do this on $C_1$ with $(u_1,s_1)$ and on $C_2$ with $(u_2,s_2)$ and the same $K$. Then $A(\psi_1(K+t))B(\psi_2(K+t))+C$ converges to $A(u_1+s_1t)B(u_2+s_2t)+C$, which vanishes at $t=i\tau$. By Hurwitz's theorem there is a nonreal zero for large $K$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}\textup{(b)}]
Combine Lemmas \ref{dep}, \ref{reduce} and \ref{tree}.
\end{proof}

\begin{remark}
Theorem \ref{main}(b) concerns the existence of a graph. For a given $G$ and $P$ with four or more elements that are not free the average can still be real-rooted, as Proposition \ref{small}(c) shows. All seven-vertex counterexamples have no free element.
\end{remark}

\section{Computations}\label{comp}
All computations are exact. The programs are in the folder \texttt{anc}. The program \texttt{check.py} computes the averages in Proposition \ref{small}(a) and (b) from the definition, by listing all linear extensions, and counts real roots by Sturm sequences. It also gives, for each of the eleven partial orders on four elements without free elements, two disjoint cycles whose average has a nonreal root. The program \texttt{census.py} treats all pairs of a labelled graph on $n\le7$ vertices and a partial order, up to isomorphism and reversal of the order. For $n=4,5,6$ these are $768$, $39{,}936$ and $6{,}029{,}312$ pairs, all with nonnegative discriminant in $y=x^2$, which means that all roots are real. For $n\le3$ the average is a matching polynomial. For $n=7$ there are $2{,}269{,}118{,}464$ pairs, of which $116$ have nonreal roots. Up to isomorphism this gives $201$ pairs $(G,P)$. They are listed in \texttt{seven\_vertex\_examples.csv}. A second program, \texttt{census\_second.py}, that computes the coefficients from traces of powers of $B$ confirmed the counts for $n=4,5,6$, and those for $n=7$ for the $46$ partial orders with at most eight linear extensions.

\section*{Proofs in Lean}
Theorem \ref{three}, Theorem \ref{main}(a) and the failure of Conjecture 7.1, by the example of Proposition \ref{small}(a), have also been proved in the proof assistant Lean 4 with its library Mathlib. For Theorem \ref{three} the positions are taken on a finite grid there and the size of the grid goes to infinity at the end. The proofs use only the three standard axioms of Lean, and a second checker, nanoda, has accepted them. Theorem \ref{main}(b) and the other parts of Proposition \ref{small} are not covered. The files are at \url{https://github.com/ZackaryLoevseth/linear-extension-roots-lean}.

\section*{Sources}
Conjecture 7.1 and its test on random pairs with at most seven vertices are Schubr's. The use of independent positions is in \cite{Cal,Tor,Sch}. I found no earlier proof or refutation of Conjecture 7.1 in a search on 26 December 2026.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT found the example in Proposition \ref{small}(a) and the case of Theorem \ref{three} in which the three marks have a fixed order. Anthropic's Claude found the extension to all laws on three marks, the seven-vertex examples and Theorem \ref{main}(b), and wrote the programs, the proofs in Lean and this text. GPT and Google's Gemini then reviewed the proofs. The copies they were given had two deliberate errors. GPT found both and Gemini found one. GPT's review also gave the case of four elements in Lemma \ref{dep}, which replaced a computer check, and a shorter argument in Lemma \ref{tree}. GPT wrote its own Lean versions of the failure of the conjecture and of Theorem \ref{main}(a) from the text alone, and these follow from the proofs in Lean.

\end{document}